\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=1in,right=1in,top=.90in,bottom=.92in]{geometry}
\usepackage{tikz,pgfplots,caption,fancyhdr}
\pgfplotsset{compat=1.18}
\definecolor{inkblue}{HTML}{214D68}
\definecolor{burnt}{HTML}{94411F}
\definecolor{edgegray}{HTML}{CCD1D4}
\newcommand{\platefont}{\small\sffamily\bfseries\color{inkblue}}
\tikzset{platehead/.style={font=\platefont}}
\pgfplotsset{paperplot/.style={axis lines=left,axis line style={black!72},tick align=outside,
tick style={black!65},ymajorgrids=true,grid style={edgegray,thin},
label style={font=\footnotesize},tick label style={font=\footnotesize},
legend style={draw=none,fill=white,font=\scriptsize,cells={anchor=west},inner sep=1.6pt},
legend pos=south east,legend cell align=left,legend image post style={scale=.8}}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Self-calibrating kinetic tomography with four fixed directions},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\TT}{\mathbb T}
\newcommand{\RR}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\grad}{\nabla}
\newcommand{\hM}{\widehat M}
\newcommand{\ha}{\widehat a}
\newcommand{\hh}{\widehat h}
\newcommand{\cV}{\mathcal V}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Self-calibrating kinetic tomography with four fixed directions}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study which diffusion coefficients can be recovered from changes in a stationary density when the probability current is multiplied by a prescribed spatial pattern. On the two-dimensional torus, suppose the baseline density is known and the stationary current is nowhere zero. The linear response fields for eight sinusoidal controls along four fixed directions determine the smooth anisotropic diffusion tensor and the current up to one common time unit. The directions are independent of the medium, but the sufficient frequency depends on it. Two quadratures separate a cubic identity from the drift equations. Projection off periodic gradients then identifies an unknown nonzero gain shared by the controls, including its sign. Under dense activity, complete response data determine the generator up to a common positive time scale. They also calibrate the gain for any nonzero current and give a two-dimensional logarithmic spectral invariant. In a one-mode Gaussian model, calibration loses information at high frequency and near equilibrium. The eight-control result requires complete fields in known coordinates, not finitely many density samples.
\end{abstract}

\section{What can a stationary density reveal?}
Consider a circle with constant diffusion and constant clockwise drift. Its stationary density is uniform for every drift speed. A small sinusoidal change in mobility changes that density. The response has an in-phase as well as an out-of-phase component. At large wavenumber the larger component measures only the product of the actuator gain and the current-to-mobility ratio. The smaller component distinguishes the two. Thus a shorter wavelength can make a local inverse possible without making the measurement more informative. Section~\ref{sec:information} quantifies this distinction.

Our problem on the torus has a tensor-valued mobility, a current of unknown direction, and a spatial scale factor that cannot be read from a single local algebraic equation. The controls are scalar functions chosen by the observer. They cannot prescribe an arbitrary source for the elliptic equation: the source itself contains the unknown current. In two dimensions the data we use are the baseline density and the eight \emph{fields} obtained by perturbing along the sine and cosine of a coordinate axis or diagonal. When the current is nowhere zero, the frequencies can be chosen sufficiently high so that these data determine the medium up to one constant. The gain is recovered absolutely. Even a control with zero response can be informative: its known gradient still constrains the current.

The physical forward mechanism is studied by Gao, Chun and Horowitz \cite{gao}. Bal and Uhlmann \cite[Secs.~3.2 and~4.3]{bal} reconstruct scalar second-order elliptic operators from internal solutions, including pointwise jet inversion, gauge constraints and oscillatory constructions of full rank. We use this internal-data perspective. Here the observations are periodic stationary responses, not independent solutions excited by boundary values. Our construction uses prescribed real waves to isolate a cubic polynomial that ties the unknown source to the tensor. An additional obstruction to exactness of a periodic one-form identifies the common gain. Inferring dynamics up to scale from stationary interventions is not a new general principle. For example, network perturbation identifiability has an extensive literature \cite{gross}, and stationary interventions on Ornstein--Uhlenbeck dynamics give another such inverse problem \cite{saleh}.

We first describe the experiment and the ambiguity of its clock. Section~\ref{sec:full} separates complete-operator uniqueness from medium-specific finite designs. Section~\ref{sec:waves} gives the prescribed directions and an algebraic conditioning bound. Section~\ref{sec:hodge} removes both the local scale ambiguity and the unknown gain. Sections~\ref{sec:operator}--\ref{sec:information} record what complete spectral data and finite-amplitude measurements do and do not provide. Section~\ref{sec:numeric} gives synthetic controls, including failures. The final section treats a finite-state comparison with a different calibration mechanism.

\section{A scalar mobility intervention}\label{sec:model}
Equip the connected torus $\TT^d=(\RR/2\pi\mathbb Z)^d$ with normalized volume $\dd\mu=(2\pi)^{-d}\dd x$. Assume the stationary density $\pi>0$ is smooth and observed, with $\int\pi\,\dd\mu=1$. Let $D$ be a smooth symmetric positive-definite diffusion tensor and $j$ a smooth stationary current satisfying $\diver j=0$. Write $M=\pi D$, uniformly positive, and $\rho=\pi f$. The probability current and forward equation are
\begin{equation}
 J[\pi f]=jf-M\grad f,\qquad \partial_t\rho=-\diver J[\rho],
 \qquad A f=\diver(M\grad f)-j\cdot\grad f.
 \label{eq:A}
\end{equation}
Here $A$ acts on relative densities and returns density derivatives; it is not asserted to generate the dynamics of $f$ without dividing by $\pi$. Write $B=j\cdot\grad$ and $a=\diver M-j$, with $(\diver M)_\ell=\sum_i\partial_i M_{i\ell}$. Thus $A=M:\grad^2+a\cdot\grad$.

For a real commanded pattern $u$ define $J_{\epsilon u}=m_\epsilon J$ with $m_\epsilon=\exp(\kappa\epsilon u)$, where $\kappa$ is one real nonzero constant shared by all patterns. If the unperturbed It\^o drift is $b$ and the diffusion coefficient in the forward equation is $D$, this requires $D_\epsilon=m_\epsilon D$ and $b_\epsilon=m_\epsilon b+D\grad m_\epsilon$. Indeed $b_\epsilon\rho-\diver(D_\epsilon\rho)=m_\epsilon[b\rho-\diver(D\rho)]$. Simply multiplying the backward generator by $m_\epsilon$ gives the forward operator $L(m_\epsilon\rho)$ and stationary density proportional to $\pi/m_\epsilon$, irrespective of the hidden kinetics. The two operations are experimentally and mathematically distinct.

Writing $f_\epsilon=\pi_{\epsilon u}/\pi$, differentiating $\diver(m_\epsilon[j f_\epsilon-M\grad f_\epsilon])=0$ gives the measured linear response
\begin{equation}
 g_u=\partial_\epsilon f_\epsilon|_0,\qquad A g_u=\kappa B u,\qquad
 \int\pi g_u\,\dd\mu=0.                                   \label{eq:response}
\end{equation}
The derivative exists by invertibility of the normalized elliptic stationary equation and smooth dependence at zero. More explicitly $\operatorname{Re}\int\bar f Af\,\dd\mu=-\int(\grad\bar f)^TM\grad f\,\dd\mu$. The adjoint has the same identity, so both kernels consist of constants. Elliptic Fredholm theory gives an inverse from zero-integral sources to functions modulo constants. The normalization in \eqref{eq:response} selects a representative, and $B u$ has zero integral. This also gives the invertible linearization for the normalized stationary equation. We write $R=A^{-1}B$ for the calibrated response on the quotient, and $\widetilde R=\kappa R$ for the measured one. In particular if $j=0$ all such measurements vanish. Multiplying $(M,j)$ by any positive constant multiplies both $A$ and $B$ by that constant and leaves all the data unchanged.

\section{Full operator and finite internal data}\label{sec:full}
\begin{prop}[Uniqueness from complete calibrated response]\label{prop:full}
Suppose two admissible media have the same $\pi$ and $R$ on every smooth pattern. If $\{j\ne0\}$ is dense for the first medium, the two pairs $(D,j)$ differ by just one positive constant.
\end{prop}
\begin{proof}
Up to smoothing terms the elliptic inverse on the quotient has principal symbol $-(\xi^TM\xi)^{-1}$. Hence the order $-1$ symbol of $R$ is $-i(j\cdot\xi)/(\xi^TM\xi)$. Equality of the symbols at a point gives
\[
 (j\cdot\xi)(\xi^TM'\xi)=(j'\cdot\xi)(\xi^TM\xi).
\]
If $j\ne0$ and $d\ge2$, the positive quadratic has no real linear factor (its restriction to any hyperplane is not identically zero). Coprimality forces it to divide the other quadratic. Thus $M'=cM,\ j'=cj$. In dimension one the ratio gives this identity directly. The positive smooth function $c=\tr M'/\tr M$ extends the relation by density. Now $A'=cA+(M\grad c)\cdot\grad$, whereas $B'=cB$. Subtracting $cAR$ from $A'R$ gives a zero operator whose order-zero symbol is
\[
 ((M\grad c)\cdot\xi)(j\cdot\xi)/(\xi^TM\xi).
\]
The product of the linear forms can vanish identically at an active point only if $\grad c=0$. Density and connectedness finish the proof. At no point was surjectivity of $B$ used.
\end{proof}
An example explains the need for lower-order information. In two dimensions put $M=I,\ j=(v,0)$ with $v\ne0$, and compare $M'=c(y)I,\ j'=c(y)(v,0)$ for a positive periodic $c$. Both currents are solenoidal. The principal symbols agree. For inputs depending only on $x$, responses also agree: $(M\grad c)\cdot\grad$ annihilates the response, which is independent of $y$. Oblique modes need not agree (Section~\ref{sec:numeric}). The proposition concerns complete fields, not just their leading high-frequency ratios.

\subsection{Rank and generic designs}
Put $h=\kappa j$ and $\Theta=(M_{\rm sym},a,h)$, where the tensor is stored by its $d(d+1)/2$ distinct entries. For a symmetric $S$, let $s(S)$ list its diagonal and upper triangular entries in matching order, doubling only the off-diagonal ones so that $M_{\rm sym}\cdot s(S)=M:S$. Set
\begin{equation}
 Z_u=(s(\grad^2g_u),\grad g_u,-\grad u),\qquad
 Z_u\Theta=0,\qquad q=\dim\Theta=d(d+5)/2.                \label{eq:jet}
\end{equation}
Pointwise rank $q-1$ determines a line. The fact that its local normalization can be made global is a separate differential constraint.

\begin{lemma}\label{lem:local}
At a point with $j\ne0$, rows $Z_u$ over all smooth controls span $\Theta^\perp$. If $j$ is nowhere zero, some finite-dimensional space $V$ of trigonometric polynomials has this spanning property at every point. Generic $K$-tuples in $V^K$ have rank $q-1$ everywhere whenever $K\ge q-1+d$.
\end{lemma}
\begin{proof}
Take any $(N,b,\ell)$ orthogonal to all rows at the given point. For frozen $N,b,\ell$, the operator $(N:\grad^2+b\cdot\grad)\widetilde R-\ell\cdot\grad$ is zero when evaluated there on any input. Testing localized waves with arbitrary cotangent direction (or taking the leading symbol of the evaluation) gives
\[
 (h\cdot\xi)(\xi^TN\xi)=(\ell\cdot\xi)(\xi^TM\xi).
\]
The divisibility argument above works for an arbitrary symmetric $N$, including zero. It gives $N=cM,\ \ell=ch$ at the point. Subtracting $c$ times the \emph{true} equation there leaves $(b-ca)\cdot\grad\widetilde R u=0$ for every $u$. Its order-zero symbol implies $((b-ca)\cdot\xi)(h\cdot\xi)=0$ for all $\xi$, so $b=ca$. Thus the annihilator is precisely the claimed line.

Choose $q-1$ spanning rows at each point. Their independence persists on a neighborhood. A finite cover yields finitely many controls whose pointwise evaluations span the hyperplane bundle $E=\Theta^\perp$. Smooth Fourier approximation preserves this by continuity of the response in smooth norms and compactness. Let $V$ be their approximants' span. The evaluation map $(x,u_1,\ldots,u_K)\mapsto (Z_{u_i}(x))_{i=1}^K$ to the total space $E^{\oplus K}$ is a submersion: it covers the identity on the base and is onto in each vertical fiber by independent variations in $V$. The rank-$r$ matrix stratum has codimension $(K-r)(q-1-r)$. Among deficient strata the smallest codimension is $K-q+2>d$ for the stated $K$. Parametric transversality gives transversality to all strata for generic choices, hence avoidance on the $d$-dimensional base. Full rank is also open by compactness.
\end{proof}
This is a medium-dependent existence theorem for eight controls in dimension two and fourteen in dimension three. It specifies neither fixed shapes nor a usable frequency cutoff. We next prescribe the shapes explicitly.

\section{The four directions}\label{sec:waves}
Let $\cV=\{(1,0),(0,1),(1,1),(1,-1)\}$. For each $v$ use the two real controls $\cos(kv\cdot x)$ and $\sin(kv\cdot x)$, $k$ a positive integer.
\begin{theorem}[Prescribed directions]\label{th:fixed}
Suppose $d=2$, $M$ is smooth uniformly positive, $j$ smooth and divergence free, and $\min_x |j(x)|>0$. Fix $\kappa\in\RR\setminus\{0\}$. There is $k_0$ such that every $k\ge k_0$ gives rank six at every point for the eight rows \eqref{eq:jet}. A common $k_0$ exists on a class with fixed $C^8$ upper bounds on $M,j$, a common positive lower ellipticity bound, $\inf_x|j|$ bounded away from zero, and $0<\kappa_-\le|\kappa|\le\kappa_+<\infty$. This existence statement does not give a numerical frequency prescription.
\end{theorem}

Figure~\ref{fig:directions} separates the pointwise rank argument from the calibration that follows in Section~\ref{sec:hodge}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\path[use as bounding box] (0,-.07) rectangle (15.2,3.66);
\node[platehead,anchor=west] at (.08,3.34) {A\quad Four directions};
\node[platehead,anchor=west] at (5.05,3.34) {B\quad What the two quadratures determine};
\draw[edgegray] (4.68,.07) -- (4.68,3.52);
\begin{scope}[shift={(1.47,1.52)},x=1.04cm,y=1.04cm]
\draw[edgegray] (-.86,0)--(1.42,0) (0,-1.16)--(0,1.22);
\foreach \x/\y in {1/0,0/1,1/1,1/-1}
  {\draw[->,draw=inkblue,very thick] (0,0)--(\x,\y);}
\fill[inkblue] (0,0) circle (1.6pt);
\node[anchor=west] at (1.03,0) {$(1,0)$};
\node[anchor=east] at (-.04,1) {$(0,1)$};
\node[anchor=west] at (1.03,1) {$(1,1)$};
\node[anchor=west] at (1.03,-1) {$(1,-1)$};
\end{scope}
\node[anchor=west] at (5.13,2.65) {$\cos(kv\!\cdot\!x),\ \sin(kv\!\cdot\!x)$};
\node[anchor=west,font=\small] at (9.55,2.65) {two response fields per direction};
\draw[edgegray] (5.13,2.27)--(15.02,2.27);
\node[anchor=west,text=inkblue] at (5.13,1.9) {$P_v:\ \operatorname{Im}/k$};
\node[anchor=west] at (8.04,1.9) {four cubic evaluations fix $(M,h)$ up to scale};
\node[anchor=west,text=burnt] at (5.13,1.17) {$E_v:\ \operatorname{Re}$};
\node[anchor=west] at (8.04,1.17) {active directions fix $a$ on the same scale};
\node[anchor=west,font=\footnotesize\sffamily] at (5.13,.37) {Dephase the complex row before taking either part.};
\end{tikzpicture}
\caption{The prescribed design and the limiting rows of Section~\ref{sec:quad} (schematic). Arrows are wavevectors, not current measurements. With $h=\kappa j\ne0$, at most one of the four lines is perpendicular to $h$ at a point. Even when $t_v=0$, $P_v$ retains its input columns. The two row families fix a pointwise line. Global calibration recovers $\kappa$ but leaves one time unit free.}
\label{fig:directions}
\end{figure}

\subsection{Two quadratures of one wave}\label{sec:quad}
Linearity lets us compute one complex response per direction. Its real and imaginary parts correspond to the two physical controls. With $v$ fixed define
\begin{equation}
 m=v^TMv,\quad b_v=h\cdot v,\quad t=t_v=b_v/m,\quad
 T=2(Mv)\cdot\grad+(a\cdot v),\quad s_v=(Tt)/m .       \label{eq:wkb}
\end{equation}
The last term of $T$ is multiplication. Conjugating gives \mbox{$e^{-ikv\cdot x}Ae^{ikv\cdot x}=-k^2m+ikT+A$}.
\begin{lemma}\label{lem:quad}
Write $z=Z_{\exp(ikv\cdot x)}$. Dephase $z$ by $e^{-ikv\cdot x}$ and take its imaginary part divided by $k$ and its real part. These two real rows converge uniformly with error $O(k^{-1})$ to
\begin{align}
 P_v&=(t\,s(vv^T),0,-v),\label{eq:P}\\
 E_v&=(s(S_v),t v,0),\qquad S_v=v\otimes\grad t+\grad t\otimes v-s_v vv^T .\label{eq:E}
\end{align}
The row operations preserve rank at every finite $k$.
\end{lemma}
\begin{proof}
Use $g_{\rm app}=e^{ikv\cdot x}\sum_{n=1}^4k^{-n}b_n$, with $b_0=0,\ b_1=-it$ and
\[
 b_n=m^{-1}(iT b_{n-1}+A b_{n-2})\quad(2\le n\le4).
\]
In particular $b_2=s_v$. Substituting and equating powers leaves the residual
\[
 Ag_{\rm app}-ik b_v e^{ikv\cdot x}
 =e^{ikv\cdot x}\big[k^{-3}(iT b_4+A b_3)+k^{-4}A b_4\big].
\]
Its ordinary integral is zero, by periodic divergence and $\diver h=0$. Its $H^2$ norm is $O(k^{-1})$, including derivatives on the phase. Elliptic regularity on the quotient and $H^4(\TT^2)\hookrightarrow C^2$ show that the exact solution differs from $g_{\rm app}$ in its first and second derivatives by $O(k^{-1})$. This estimate is unaffected by any additive normalization constant. The last two amplitudes have $C^2$ contribution $O(k^{-1})$. Differentiating the first two gives a leading Hessian $ik t vv^T$ after dephasing, followed by $S_v$. The gradient has leading real part $tv$. The input column is exactly $-ikv$. This proves the limits. Dephasing rotates the two real rows, then multiplication of one row by $1/k$ is invertible.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:fixed}]
Let $F$ consist of the eight limiting rows. The true tuple belongs to $\ker F$, either by passage to the limit or because $M:S_v+t\,a\cdot v=0$. A tuple $(N,b,\ell)$ in this kernel satisfies, from the principal rows, the four equations $p(v)=0$ with
\[
 p(v)=(h\cdot v)(v^TNv)-(\ell\cdot v)(v^TMv).
\]
A homogeneous binary cubic vanishing on the axes has only its two mixed coefficients left. Evaluating on $(1,1)$ and $(1,-1)$ then forces both to vanish. Thus $p$ vanishes identically. As in Lemma~\ref{lem:local}, $N=cM$ and $\ell=ch$. After subtracting $c\Theta$, the other four rows give $t_v v\cdot(b-ca)=0$. Nonzero $h$ can be perpendicular to at most one of these four lines. Such a direction has $t_v=0$, but its principal row still imposes $\ell\cdot v=0$. The remaining directions span the plane, so $b=ca$. The kernel has dimension one. The sixth singular value of $F(x)$ is positive and continuous on a compact set. By Lemma~\ref{lem:quad} the transformed finite-$k$ matrix has positive sixth singular value for every sufficiently large $k$. The true tuple is always in its kernel, so the rank is exactly six.

For the class version, the local jets entering $F$ range in a compact set after closure, with ellipticity and excitation retained. The preceding algebra therefore gives a positive uniform lower bound there. The amplitudes $b_1,\ldots,b_4$ use at most zero through three coefficient derivatives, respectively. Applying $A$ and differentiating twice uses at most seven. A common $C^8$ bound therefore suffices for the residual estimate. Uniform elliptic regularity and the coercivity/Poincar\'e estimate for the quotient give a uniform inverse estimate from $H^2$ to $H^4$. There are only four $v$, so these estimates give uniform convergence on the specified class.
\end{proof}

\subsection{How much of the margin is algebraic?}
In coordinate order $(M_{11},M_{12},M_{22},h_1,h_2)$ write $M=\left(\begin{smallmatrix}A_1&B_1\\B_1&C_1\end{smallmatrix}\right)$, $h=(p,q_1)$. Delete the two identically zero drift columns from the four principal rows, then multiply row $v$ by $m_v$. With $m_\pm=A_1\pm2B_1+C_1$ the matrix becomes
\[
 P_c=\begin{pmatrix}
 p&0&0&-A_1&0\\
 0&0&q_1&0&-C_1\\
 p+q_1&2(p+q_1)&p+q_1&-m_+&-m_+\\
 p-q_1&-2(p-q_1)&p-q_1&-m_-&m_-
 \end{pmatrix}.
\]
Expanding its five signed maximal minors in column order, starting with a positive sign, gives
\[
 4(A_1q_1^2-2B_1pq_1+C_1p^2)\,(A_1,B_1,C_1,p,q_1).
\]
For instance the first minor is $4A_1(A_1q_1^2-2B_1pq_1+C_1p^2)$, and the rest follow because the cofactor vector and the displayed vector lie in the same one-dimensional kernel. The scalar in parentheses is $h^T\operatorname{adj}(M)h$.

Suppose $\lambda I\le M\le\Lambda I$ and $0<H_*\le|h|\le H^*$. Set
\[
 L=\sqrt{26(H^*)^2+18\Lambda^2},\qquad
 p_*=\frac{2\sqrt2\,\lambda^2 H_*^2}{\Lambda L^3},\qquad
 g_*=\frac{H_*}{2\sqrt2\,\Lambda}.
\]
Cauchy--Binet identifies the cofactor norm with the product of the four positive singular values. Its lower bound is $4\sqrt2\,\lambda^2H_*^2$. Summing the squared entries gives $\|P_c\|_F^2\le13(H^*)^2+18\Lambda^2\le L^2$: the current contributes $|h|^2+6[(p+q_1)^2+(p-q_1)^2]=13|h|^2$, and $m_\pm\le2\Lambda$. Dividing by the first three singular values and undoing row multiplication gives $\sigma_4(P)\ge p_*$. For the drift block $G=(t_v v^T)_v$, expansion shows
\[
 \sum_v(h\cdot v)^2(w\cdot v)^2\ge \tfrac12 |h|^2 |w|^2 .
\]
Indeed, writing $h=(p,q_1), w=(r,s)$, subtracting the right side leaves $\tfrac32(ps+q_1r)^2+\tfrac52(pr+q_1s)^2$. Since $m_v\le2\Lambda$, dividing the squared summands by $m_v^2$ yields $\sigma_2(G)\ge g_*$. Let $T_*$ denote the operator norm of the Hessian block of the $E_v$ (or its supremum over the medium). Then
\begin{equation}
 \sigma_6(F)\ \ge\ \gamma_*=
 \left[p_*^{-2}+g_*^{-2}(1+T_*/p_*)^2\right]^{-1/2}.       \label{eq:margin}
\end{equation}
To see this, decompose a test vector into $c\Theta+(w,z)$ with the principal coordinates $w$ perpendicular to $(M_{\rm sym},h)$. The first block bounds $|w|\le\norm{F(w,z)}/p_*$. The second gives $g_*|z|\le\norm{F(w,z)}+T_*|w|$. Together these control distance to $\ker F$. For each unit direction $e$ let $|\partial_e h(x)|\le J_1$ and $\|\partial_e M(x)\|_{\rm op}\le H_1$ uniformly in $x$; take $A_0\ge\sup |a|$. With
\[
 T_1=J_1/\lambda+H^*H_1/\lambda^2,\qquad
 S_0=(2\Lambda T_1+A_0 H^*/\lambda)/\lambda,
\]
we have $|\grad t|\le T_1/|v|$, $|s_v|\le S_0/|v|^2$. Equation \eqref{eq:E} and the conversion to doubled off-diagonal coordinates give $T_*\le2\sqrt2(2T_1+S_0)$. If an operator-norm remainder estimate is $C_{\rm rem}/k$ for the stacked rows, then $k\ge2C_{\rm rem}/\gamma_*$ suffices for margin $\gamma_*/2$. The quotient elliptic estimate enters $C_{\rm rem}$; the explicit algebraic bound has not eliminated that analytic constant.

\subsection{Other dimensions and the number of controls}
For $d\ge2$, a prescribed cubic-unisolvent collection consists of the $e_i$, the $e_i\pm e_j$ for $i<j$, and the $e_i+e_j+e_\ell$ for $i<j<\ell$. The axes fix the pure cubics, the signed pairs fix the two-variable mixed terms, and the triples determine the remaining coefficients one at a time. For the drift block the condition $(h\cdot v)(z\cdot v)=0$ on the axis and pair directions already annihilates this quadratic identically, hence $z=0$. The same construction gives $2\binom{d+2}{3}$ real patterns. In higher dimension take more terms in the recurrence of Lemma~\ref{lem:quad}: for integer $s>d/2$, a residual beginning at order $k^{1-n}$ after $n$ amplitudes has $H^s$ norm $O(k^{1-n+s})$, and $H^{s+2}\hookrightarrow C^2$. Thus sufficiently many amplitudes suffice for fixed smooth coefficients. In three dimensions this gives twenty explicit controls versus fourteen generic ones. In two dimensions three paired single waves cannot identify even every constant anisotropic medium: for a constant medium each direction $v$ determines only the ratio $(j\cdot v)/(v^TMv)$ at calibrated gain. The three homogeneous linear constraints on five coordinates leave a space of dimension at least two, with nearby positive tensors still admissible. No minimality among unrestricted controls follows.

\section{Recovering the gain and the clock}\label{sec:hodge}
\begin{theorem}[Global calibration]\label{th:gain}
For any finite family with rank $q-1$ everywhere, and $j\not\equiv0$, the measured fields and baseline determine $\kappa$ uniquely and determine $D,j$ up to one positive global multiplier. In particular this holds for the patterns of Theorem~\ref{th:fixed}. The rank assumption and the data apply to linear response.
\end{theorem}
\begin{proof}
The true tuple is nonvanishing since $M>0$. In its kernel line choose the unique representative $(\hM,\ha,\hh)$ with $\tr\hM=1$. This representative is smooth, with positive tensor, and $(M,a,\kappa j)=\tau(\hM,\ha,\hh)$ for $\tau>0$. The equation $a=\diver M-j$ now gives
\begin{equation}
 \grad\log\tau=\Omega_0+\beta\Omega_1,\qquad
 \Omega_0=\hM^{-1}(\ha-\diver\hM),\quad \Omega_1=\hM^{-1}\hh,\quad
 \beta=\kappa^{-1}.                                             \label{eq:exact}
\end{equation}
Let $Q$ be orthogonal projection in ordinary vector $L^2(\dd\mu)$ off the subspace of periodic gradients. Equivalently, subtract $\grad\phi$ where $\Delta\phi=\diver w$ and $\int\phi\,\dd\mu=0$. The constant part of $w$ is \emph{retained} by $Q$. Applying $Q$ to \eqref{eq:exact} yields
\begin{equation}
 \beta=-\frac{\ip{Q\Omega_0}{Q\Omega_1}}{\norm{Q\Omega_1}^2}.    \label{eq:gain}
\end{equation}
In fact $\Omega_1=\kappa M^{-1}j$. If $Q\Omega_1=0$, $M^{-1}j$ would be a periodic gradient and $\int j^TM^{-1}j\,\dd\mu=0$ by $\diver j=0$. Positivity rules this out for $j\not\equiv0$. Hence \eqref{eq:gain} determines even the sign of the gain. For exact data the residual after projection vanishes, since the true $\beta$ solves \eqref{eq:exact}. The field on the right is thus a periodic gradient, not merely curl-free. Integrate it to obtain $\log\tau$ modulo a constant and recover $D=\tau\hM/\pi$ and $j=\beta\tau\hh$. A second admissible medium reproducing the data would have the same line, normalized representative, $\beta$ and gradient of $\log\tau$. Only the arbitrary integration constant remains. Conversely this change of clock is invisible by \eqref{eq:response}.
\end{proof}
A curl-only test would miss the periods of a one-form on the torus. The elementary case of constant nonzero $j$ and constant $M$ puts $\Omega_1$ entirely in the harmonic component. Calibration that discarded this component would have a zero denominator even there. Sufficiently rich data also permit checks not used to fit the gain: the full projected residual $Q(\Omega_0+\beta\Omega_1)$ must vanish, $j$ must be divergence free, and an independent pattern must satisfy the response equation.

For $M\le\Lambda I$ the calibration denominator has the lower bound
\begin{equation}
 \norm{Q\Omega_1}\ \ge\
 |\kappa|\,\frac{\int j^TM^{-1}j\,\dd\mu}{\norm j}
 \ \ge\ |\kappa|\norm j/\Lambda.                             \label{eq:denom}
\end{equation}
Indeed $Qj=j$, so Cauchy--Schwarz applied to its pairing with $Q\Omega_1$ gives the first inequality. Linearizing the scalar quotient at exact data gives $|\delta\beta|\le(\norm{\delta Q\Omega_0}+|\beta|\norm{\delta Q\Omega_1})/\norm{Q\Omega_1}$ to first order. This is a calibration-stage bound. Perturbation of the normalized nullvector also costs the inverse rank margin, and a derivative of that nullvector is needed for \eqref{eq:exact}. Even at fixed good rank the direct formula uses derivatives through order three of the responses and order two of the controls. No sampling stability estimate follows.

The force field $M^{-1}j$ and its integrals around known loops are clock-invariant. For an isothermal overdamped diffusion with even time-reversal coordinates, the spatial dissipation density is $j^TM^{-1}j$ with our volume convention. Its normalized profile is identifiable, but its integral (the dimensional rate) scales by the unknown clock. Also, in two dimensions a divergence-free zero-mean current has a periodic stream function and therefore a zero at an extremum. Nonzero net winding is necessary, not sufficient, for the nowhere-zero hypothesis used for the eight-wave guarantee.

\section{What the response spectrum measures}\label{sec:operator}
In this section $R$ denotes the \emph{complete calibrated operator} modulo constants. Let $H=-\diver(M\grad)$, positive and invertible on the zero-mean quotient, and keep $B=j\cdot\grad$. Endow $H^1/\RR$ (complexified) with the energy inner product $\ip f g_E=\int(\grad\bar f)^TM\grad g\,\dd\mu$. The compact skew-adjoint energy-space decomposition used here also appears for nonreversible Langevin samplers \cite[Lemmas~4--5]{duncan}. We describe how it appears in the measured response.
\begin{prop}\label{prop:cayley}
Let $K=H^{-1}B$. Then
\[
 R=-(I+K)^{-1}K,\qquad U=I+2R=(I+K)^{-1}(I-K).
\]
The operator $U$ is unitary in energy. Reversing $j$ at fixed $M,\pi$ gives $R^{\rm rev}=-U^{-1}R$. For every nonzero eigenvalue $z$ of $\widetilde R=\kappa R$,
\begin{equation}
 \kappa=-|z|^2/\operatorname{Re}z.                            \label{eq:specgain}
\end{equation}
There is such an eigenvalue if $j\not\equiv0$.
\end{prop}
\begin{proof}
For $f,g$ in the energy space, $\ip f {Kg}_E=\int\bar f B g\,\dd\mu=-\ip{Kf}g_E$ by integration by parts. $B:H^1\to L^2$ and the elliptic inverse maps to $H^2$, compactly included in $H^1$. Thus $K$ is compact skew-adjoint. Factoring $A=-(H+B)$ gives the two identities. Since $(I+K)^*=I-K$ in energy, the Cayley transform is unitary. It follows that $R^{*E}+R+2R^{*E}R=0$. Replacing $K$ by $-K$ gives the reversal formula. If $i\omega$ is a nonzero eigenvalue of $K$, then
\[
 r=\frac{-i\omega}{1+i\omega},\qquad
 \operatorname{Re}r=-|r|^2,\qquad |r+1/2|=1/2.
\]
The point $-1$ is not in the spectrum of $R$ because $I+R=(I+K)^{-1}$ is invertible. Multiplication by the real $\kappa$ gives \eqref{eq:specgain}. Finally $B$ is nonzero for $j\not\equiv0$, as can be seen by a local test function, and $K$ is then a nonzero compact normal operator with a nonzero eigenvalue.
\end{proof}
Thus complete measured response permits gain calibration even with open stagnant regions. Proposition~\ref{prop:full} still needs dense activity for the subsequent generator identification. Energy unitarity is not ordinary $L^2$ normality. More importantly, compressing a response and inverting a compressed generator are different operations: $P A^{-1}B P$ need not equal $(PAP)^{-1}PBP$ on the observed subspace. Observing a finite matrix does not by itself justify the circle identity or \eqref{eq:specgain}.

\begin{prop}[Two-dimensional logarithmic invariant]\label{prop:log}
Let $(i\omega_n)$ denote the nonzero eigenvalues of $K$ with multiplicity, ordered by decreasing modulus (with zeros appended if necessary), and let $r_n=-i\omega_n/(1+i\omega_n)$. Then
\begin{equation}
 \lim_{N\to\infty}\frac{\sum_{n\le N}|r_n|^2}{\log N}
 =\lim_{N\to\infty}\frac{\sum_{n\le N}\omega_n^2}{\log N}
 =\frac1{8\pi}\int_{\TT^2}\frac{j^T M^{-1}j}{\sqrt{\det M}}\,\dd x .
 \label{eq:log}
\end{equation}
The integral on the right uses ordinary coordinate area, \emph{not} normalized volume.
\end{prop}
\begin{proof}
The unitary change $f\mapsto H^{1/2}f$ from energy to the zero-mean $L^2$ space sends $K$ to $T=H^{-1/2}BH^{-1/2}$. Elliptic complex powers, with the constant mode removed, give a classical operator of order $-1$ with principal symbol $i(j\cdot\xi)/(\xi^TM\xi)$. Thus $T^*T$ is positive of order at most $-2$ in dimension two, with leading symbol $(j\cdot\xi)^2/(\xi^TM\xi)^2$. Its positive eigenvalues are $\omega_n^2$. For this positive operator, the Weyl law of order $-2$ \cite[Theorem~6.4, Eq.~(6.2)]{ponge} gives $n\omega_n^2\to C$. Summing $\omega_n^2=(C+o(1))/n$ gives the ordinary logarithmic limit, with
\[
 C=\frac1{2(2\pi)^2}\int_{\TT^2}\int_{S^1}
      \frac{(j\cdot\xi)^2}{(\xi^TM\xi)^2}\,\dd S(\xi)\,\dd x .
\]
Ellipticity of $T^*T$ is not needed, so vanishing in perpendicular directions causes no difficulty. Diagonalizing $M$ and integrating on the circle gives $\int_{S^1}(\xi^TM\xi)^{-1}\dd S=2\pi/\sqrt{\det M}$. Differentiation in matrix direction $jj^T$ evaluates the angular integral as $\pi j^TM^{-1}j/\sqrt{\det M}$. Finally $|r_n|^2=\omega_n^2/(1+\omega_n^2)$ and the summable difference is bounded by $\omega_n^4$, since $T^*T$ is Hilbert--Schmidt. This proves both limits.
\end{proof}
The determinant weight in \eqref{eq:log} makes the expression clock-invariant in two dimensions. It is not the dimensional entropy production rate. Nor does the limiting statement justify extracting it accurately from a small observed spectrum.

\section{Finite amplitude and an information cost}\label{sec:information}
For a \emph{known} finite log-mobility $u$ (actual multiplier $e^u$), write $f=\pi_u/\pi$. Expanding the exact stationary equation gives
\begin{equation}
 M:\big[\grad^2f+\sym(\grad u\otimes\grad f)\big]
   +a\cdot\grad f - f j\cdot\grad u=0.                       \label{eq:finite}
\end{equation}
Here $\sym$ averages a matrix and its transpose. This is linear in $(M,a,j)$. At $u=\epsilon w$ the row divided by $\epsilon$ tends in the uniform topology to the calibrated response row; this follows from smooth dependence of $f$ in $C^2$ with $f|_0=1$. A compact-torus positive rank margin therefore persists for sufficiently small calibrated amplitudes. With unknown gain, $\kappa$ multiplies the mixed tensor term too, and \eqref{eq:gain} does not apply directly to arbitrary finite differences. Estimating eight linear response fields with symmetric differences would use sixteen changed stationary states plus the baseline, not eight scalar measurements.

\begin{prop}[Calibration information in one Fourier mode]
On the circle with constant $M,j$ let $q_0=j/M\ne0$. For $u=e^{ikx}$, $k>0$, observe the real and imaginary parts of its response coefficient with independent Gaussian errors of variance $v_0>0$. For unknown $\kappa\ne0$ and unknown nuisance $q_0$, the profiled Fisher information for $\kappa$ is
\begin{equation}
 {\cal I}_{\kappa\mid q_0}=\frac1{v_0}\frac{q_0^4}{(k^2+q_0^2)^2}.       \label{eq:fisher}
\end{equation}
\end{prop}
\begin{proof}
Substitution in \eqref{eq:response} gives $z=-\kappa i q_0/(k+iq_0)$. The quadrature mean vector equals $\kappa r(q_0)$ with $r=(-q_0^2,-kq_0)/(k^2+q_0^2)$. Profiling projects the gain column $r$ perpendicular to the nuisance column $\kappa r'$. Thus $v_0{\cal I}_{\kappa\mid q_0}=\det(r,r')^2/|r'|^2$. Direct differentiation gives $\det(r,r')=-kq_0^2/(k^2+q_0^2)^2$ and $|r'|^2=k^2/(k^2+q_0^2)^2$. This yields \eqref{eq:fisher}.
\end{proof}
For a regular unbiased estimator the variance is at least $v_0(k^2+q_0^2)^2/q_0^4$. The leading imaginary quadrature at large $k$ sees $\kappa q_0/k$ (up to sign), whereas the real one separating the parameters is of order $\kappa q_0^2/k^2$. If a separate observation model gave $v_0$ proportional to $1/(n\epsilon^2)$, the necessary scale of $n$ for fixed precision at high frequency would grow as $k^4/(\epsilon^2 q_0^4)$. This implication is conditional on that variance assumption. It is neither a particle-count budget for the torus design nor a claim about optimal multi-frequency estimation.

Figure~\ref{fig:information} shows the exact one-mode loss with the nuisance parameter present.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{loglogaxis}[paperplot,width=.59\linewidth,height=4.25cm,
 xmin=.84,xmax=19,ymin=0.000008,ymax=.55,xmode=log,log basis x=2,
 xtick={1,2,4,8,16},xticklabels={1,2,4,8,16},
 ytick={0.00001,0.001,0.1},yticklabels={$10^{-5}$,$10^{-3}$,$10^{-1}$},
 xlabel={Wavenumber $k$},ylabel={$v_0\,{\cal I}_{\kappa\mid q_0}$}]
\addplot[draw=inkblue,very thick,domain=1:16,samples=70] {1/((1+x^2)^2)};
\addplot[only marks,mark=*,mark size=2pt,draw=inkblue,fill=white] table[x=k,y=information,col sep=comma,row sep=crcr]{
k,information\\
1,0.25\\
2,0.04\\
4,0.0034602076124567475\\
8,0.00023668639053254438\\
16,1.5140274644582053e-05\\
};
\end{loglogaxis}
\end{tikzpicture}
\caption{Calibration information for the constant one-mode circle model, in units of $1/v_0$. The curve is the exact formula \eqref{eq:fisher} evaluated at $q_0=1$, not a fit. The circles mark five integer wavenumbers; the smooth curve displays the dependence of the formula on $k$. This is not a noise model for the two-dimensional numerical reconstructions.}
\label{fig:information}
\end{figure}

\section{Synthetic controls and failures}\label{sec:numeric}
To distinguish the rank statement from accuracy at a finite resolution, consider the manufactured smooth medium on the $2\pi$-periodic square
\begin{align*}
 M_{11}&=1.2+0.07\cos x+0.04\sin y,&
 M_{22}&=0.8+0.05\sin x-0.03\cos y,\\
 M_{12}&=0.12+0.03\cos(x+y),\\
 j_1&=1+0.10\cos y+0.05\cos(x+y),&
 j_2&=0.3+0.08\cos x-0.05\cos(x+y).
\end{align*}
We used two spectral discretizations. Neither inverse fits a finite Fourier family of unknown coefficients. At each point the smallest right singular vector of the eight-row matrix gives the normalized line. The mixed-pattern test uses a known gain. The fixed-wave test estimates its unknown gain by projecting both fields in \eqref{eq:exact} off the periodic gradients. Both tests then solve for $\log\tau$ with zero spatial mean, so coefficient errors use the geometric-mean clock. A separate pattern tests the reconstructed differential equation.

\paragraph{Mixed low-frequency patterns.}
In the first test, eight fixed real patterns are seeded Gaussian sums of sine and cosine waves at eleven integer directions, scaled to unit root-mean-square amplitude. A dense Fourier collocation solve at calibrated gain gives relative errors in the reconstructed tuple $(M,a,j)$ of $4.86\times10^{-3}$, $3.68\times10^{-6}$ and $4.26\times10^{-9}$ on square grids of side $9$, $13$ and $17$. On the last grid the held-out equation has RMS residual $1.58\times10^{-9}$ and a centered finite difference at amplitudes $\pm10^{-4}$ agrees with the first linear response to relative error $1.84\times10^{-9}$. Using $\pi$ proportional to $\exp(0.25\cos x+0.15\sin y)$ on the same grid gives the same coefficient error to three significant figures. Centered, RMS-normalized Gaussian grid draws with relative amplitudes $10^{-6},10^{-4},10^{-3}$ without derivative regularization give tuple errors $5.01\times10^{-5},5.01\times10^{-3},5.06\times10^{-2}$. This test concerns mixed patterns, not the four prescribed directions.

\paragraph{Fixed waves.}
A second implementation uses FFT collocation, a mean gauge and preconditioned GMRES for the forward equations. At gain $2.3$ the design of Theorem~\ref{th:fixed} gives the following results. The reported row error is the maximum over grid points of the Frobenius norm of the difference between the transformed eight-row matrix and $F$.
\begin{center}
\begin{tabular}{rrrrr}\toprule
Grid side & $k$ & $\min\sigma_6$ & Max.\ row error & Relative tuple error\\\midrule
25 & 1  & 0.6263 & 2.992   & $5.42\times10^{-13}$\\
33 & 2  & 0.7631 & 1.177   & $1.71\times10^{-12}$\\
49 & 4  & 0.7818 & 0.3519  & $2.26\times10^{-12}$\\
65 & 8  & 0.7867 & 0.09268 & $2.01\times10^{-12}$\\
97 & 16 & 0.7876 & 0.02348 & $1.20\times10^{-11}$\\\bottomrule
\end{tabular}
\end{center}
The limiting grid margin is about $0.788$. The relative gain error over these five noiseless trials is below $4\times10^{-14}$. A more anisotropic medium with negative gain $-0.7$ yields relative tuple error $2.93\times10^{-12}$ at $(49,4)$. For a constant horizontal current at $(N,k,\kappa)=(49,4,2.3)$, the vertical sine and cosine give zero responses. Their commanded gradients still impose $h_2=0$. With all eight dephased rows, the grid minimum of $\sigma_6$ is $0.761591$ and the tuple error is $1.26\times10^{-12}$. Removing the two vertical rows before the pointwise SVD leaves rows $1,2,5,6,7,8$ in direction-pair order; the grid minimum then falls to $1.56\times10^{-4}$. For coefficients oscillating at spatial frequency six at gain $1.7$, keeping $k=16$ while increasing the grid side from $129$ to $161$ reduces the tuple error from $5.15\times10^{-8}$ to $5.72\times10^{-10}$, even though the relative algebraic solve residuals were already of order $10^{-12}$. The latter do not certify continuum accuracy. A symbolic minor calculation checks the cofactor formula, and $10\,000$ random elliptic/current trials give an observed minimum ratio of actual to estimated principal margin about $48.3$. The random test is not a proof of a uniform bound.

\paragraph{Weak excitation, spatial clocks and miscalibration.}
At $k=4$ on the $49^2$ grid, scaling the current while keeping absolute response-noise RMS approximately $3.3\times10^{-6}$ gives the following results using seeded Gaussian draws, centered and RMS-normalized separately for each complex response field. The last column is the relative residual on one held-out equation.
\begin{center}
\begin{tabular}{rrrr}\toprule
Current factor & Relative tuple error & Relative gain error & Held-out residual\\\midrule
1    & $5.49\times10^{-4}$ & $1.87\times10^{-7}$ & $2.99\times10^{-4}$\\
0.1  & $6.45\times10^{-3}$ & $5.57\times10^{-5}$ & $3.01\times10^{-3}$\\
0.01 & $6.52\times10^{-2}$ & $4.07\times10^{-2}$ & $3.02\times10^{-2}$\\\bottomrule
\end{tabular}
\end{center}
Figure~\ref{fig:synthetic} contrasts this noisy test with the noiseless rank margins above.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\node[platehead,anchor=west] at (.02cm,3.65cm) {A\quad Noiseless rank margin};
\node[platehead,anchor=west] at (8.30cm,3.65cm) {B\quad Weak current with grid noise};
\begin{axis}[paperplot,axis x line*=bottom,axis y line*=left,axis line style={/tikz/arrows=-},at={(1.50cm,0cm)},anchor=south west,scale only axis,width=5.67cm,height=3.22cm,xmode=log,log basis x=2,
 xmin=.8,xmax=19,ymin=.6,ymax=.81,xtick={1,2,4,8,16},xticklabels={1,2,4,8,16},
 ytick={.60,.65,.70,.75,.80},yticklabels={0.60,0.65,0.70,0.75,0.80},
 xlabel={Wavenumber $k$},ylabel={Grid minimum of $\sigma_6$}]
\addplot[inkblue,only marks,mark=*,mark size=2pt] table[x=k,y=margin,col sep=comma,row sep=crcr]{
k,grid,margin,limiting\\
1,25,0.6263365799167069,0.7879060586991934\\
2,33,0.7630720281112385,0.7880555759552564\\
4,49,0.7817720736561719,0.787924230160377\\
8,65,0.786664917772665,0.7878633376568499\\
16,97,0.7875896128150143,0.7878584905238412\\
};
\addplot[burnt,only marks,mark=+,mark size=3.8pt,thick] table[x=k,y=limiting,col sep=comma,row sep=crcr]{
k,grid,margin,limiting\\
1,25,0.6263365799167069,0.7879060586991934\\
2,33,0.7630720281112385,0.7880555759552564\\
4,49,0.7817720736561719,0.787924230160377\\
8,65,0.786664917772665,0.7878633376568499\\
16,97,0.7875896128150143,0.7878584905238412\\
};
\legend{Finite $k$,Limiting rows}
\end{axis}
\begin{loglogaxis}[paperplot,axis x line*=bottom,axis y line*=left,axis line style={/tikz/arrows=-},at={(10.03cm,0cm)},anchor=south west,scale only axis,width=5.67cm,height=3.22cm,xmin=.007,xmax=1.4,x dir=reverse,
 ymin=.00000007,ymax=.14,xtick={1,.1,.01},xticklabels={1,0.1,0.01},
 ytick={.0000001,.00001,.001,.1},yticklabels={$10^{-7}$,$10^{-5}$,$10^{-3}$,$10^{-1}$},
 xlabel={Current factor},ylabel={Relative error}]
\addplot[inkblue,only marks,mark=*,mark size=1.05pt] table[x=factor,y=tuple,col sep=comma,row sep=crcr]{
factor,tuple,gain\\
1.0,0.0005485743005470241,1.871999004698921e-07\\
0.1,0.006448700628104708,5.5748111848719084e-05\\
0.01,0.06519691124996893,0.04068309028950945\\
};
\addplot[burnt,only marks,mark=square,mark size=1.15pt,line width=.5pt] table[x=factor,y=gain,col sep=comma,row sep=crcr]{
factor,tuple,gain\\
1.0,0.0005485743005470241,1.871999004698921e-07\\
0.1,0.006448700628104708,5.5748111848719084e-05\\
0.01,0.06519691124996893,0.04068309028950945\\
};
\legend{Tuple,Gain}
\end{loglogaxis}
\end{tikzpicture}
\caption{Two separate synthetic controls with common gain $2.3$. \textbf{A:} The finite-$k$ and limiting matrices are evaluated on the same grid at each $k$; grid side increases from 25 to 97. The points describe one medium, not a frequency cutoff. \textbf{B:} The grid side and wavenumber are fixed at 49 and 4. Reducing the current under approximately fixed absolute response-noise RMS increases the observed errors. The markers are individual seeded trials, not confidence limits.}
\label{fig:synthetic}
\end{figure}

For the shear-clock example after Proposition~\ref{prop:full}, take $v=0.8$, $c(y)=1+0.35\cos y$. Oblique waves $(1,1)$ and $(16,16)$ distinguish the two full responses by relative differences $14.55\%$ and $0.815\%$, respectively. The theoretical equality on the axial wave is reproduced to rounding error.

Giving the four direction pairs gain offsets $0,+5\%,-3\%,+2\%$ violates the common-gain model. Fitting it nonetheless gives a $2.49\%$ tuple error, $0.955\%$ gain error, a maximal seventh singular value $0.0178$, a projected consistency RMS $0.0231$, and a $1.63\%$ held-out residual. This detects the particular mismatch, not every off-target intervention. A finite set of density samples alone cannot describe arbitrary smooth coefficients. The noise here is not a likelihood for trajectory or particle counts.

\paragraph{Full discretized generator versus observed compression.}
In a Fourier--Galerkin test with the more strongly modulated medium on a $41^2$ coefficient grid, the Hermitian matrix $H$ and skew-Hermitian $B$ are compressed \emph{before} forming the response. At 48, 120 and 288 nonconstant modes, the energy-unitarity and reversal relative defects are below $4\times10^{-16}$, and the largest $|\operatorname{Re}r+|r|^2|$ is below $2.1\times10^{-15}$. Instead compressing a response formed on 624 modes down to 24 observed modes gives circle defect $0.00429$, with gain estimates from $1.251$ to $2.300$ for retained $|r|>0.01$ at true gain $2.3$. This difference is not explained by roundoff. A constant example, $M_{11}=1.2,\ M_{12}=0.12,\ M_{22}=0.8,\ j=(1,0.3)$, has predicted logarithmic spatial-frequency shell coefficient $2.856241696$. The last two normalized shell sums give $2.856307753$ on $256<|\ell|\le512$ and $2.856365644$ on $512<|\ell|\le1024$. In two dimensions mode count grows quadratically with spatial cutoff, so the $\log N$ coefficient in \eqref{eq:log} is half the spatial $\log k$ coefficient. This shell check does not establish finite-spectrum convergence for inhomogeneous media.

\section{A finite-state comparison}\label{sec:discrete}
The discrete case illustrates why irreversibility need not leave just one unknown clock. Its data and argument differ from the continuum result. Let $L$ be an irreducible continuous-time generator in the column convention, $p$ its stationary probability vector, and $H_0=\{x:\mathbf 1^Tx=0\}$. Change only the two rates on edge $e=(i,j)$ to obtain stationary vector $p+\Delta p_e$. Since $L p=0$,
\[
 L\Delta p_e=-(L_{\rm new}-L)(p+\Delta p_e)\ \in\ \RR\,b_e,\qquad b_e=e_j-e_i .
\]
This exact single-edge collinearity belongs to the finite-response and mutual-linearity theory \cite{aslyamov,bebon}. The nonzero direction of $\Delta p_e$ is the datum; the strength of each discrete intervention need not be calibrated.

\begin{prop}
Suppose the responsive probed edges form a spanning vertex-biconnected graph on at least three vertices. The baseline $p$ and the response lines $\RR\Delta p_e$ determine $L$ up to a single positive multiplier, including its unprobed rates.
\end{prop}
\begin{proof}
On $H_0$, $L$ is invertible. For any second admissible generator $L'$ fitting the data, $T=L'|_{H_0}(L|_{H_0})^{-1}$ has every targeted $b_e$ as an eigenvector, by nonzero collinearity in both models. Orient the edges of a simple cycle consistently. Their incidence vectors sum to zero and have no other independent relation: balancing each vertex forces all weights in a relation to agree. Applying $T$ to the relation equates the eigenvalues on the cycle. In a vertex-biconnected graph any two incident edges $xy,xz$ lie on a simple cycle because $y,z$ remain joined after deleting $x$. Since the graph is connected, equality propagates through chains of incident edges. Its incidence vectors span $H_0$ (e.g., use a spanning tree), hence $T=cI$. The common $p$ supplies the remaining direction in $\RR^n=H_0\oplus\RR p$. With irreducibility and nonnegative off-diagonal rates the scalar is positive.
\end{proof}
A responsive spanning cycle therefore suffices with $n$ single-edge settings and the baseline. Each setting provides a full stationary probability vector, not one scalar observation. Pure symmetric barrier changes are silent at equilibrium, and on any edge whose baseline flux is balanced. There is no necessity assertion for general constrained graphs. In dense examples at $n=3,4,6,8,12$, the cycle fit has linear nullity one and relative rate errors below $3.8\times10^{-14}$. A star on the same sizes has nullity $n-1$. Two driven triangles sharing only one vertex admit independent common rescalings of the rates on each triangle: at a stationary state the balances at the two nonarticulation vertices in each triangle force the third balance within that block too. The same reasoning applies after independent symmetric edge-barrier changes. In twenty such synthetic settings, multiplying the triangle rates by $7$ and $0.13$ changes stationary probabilities by at most $2.45\times10^{-15}$. Joint perturbation sensitivity and network design long predate this comparison \cite{gross}. The proof explains a sufficient incidence condition, not a universal graph criterion for all interventions.

The continuum results rely on observing all relative density fields in known coordinates, on smooth coefficients and on the specified current-scaling channel. For example, adjoining an independent hidden driven cycle leaves the observed marginal unchanged under interventions confined to the observed subsystem, while adding dissipation. An actuator with a spatially varying gain or independent gains for different patterns lies outside the calibration theorem. An open stagnant region lies outside our complete-generator uniqueness proof; no propagation from the active region is assumed. Neither an explicit affordable bandwidth nor validation on a physical actuator has been obtained here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. OpenAI Astra 6.2 assisted with manuscript preparation, figure design, and replay of the numerical controls. The results are presented with written proofs. No human proof verification or formalization is claimed.
\end{document}